\documentclass[11pt]{article}
\usepackage{iftex}
\ifPDFTeX
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{XCharter}
\usepackage[latin,english]{babel}
\usepackage{newunicodechar}
\newunicodechar{≠}{\ensuremath{\neq}}
\newunicodechar{¬}{\ensuremath{\neg}}
\newunicodechar{∀}{\ensuremath{\forall}}
\newunicodechar{ℚ}{\ensuremath{\mathbb{Q}}}
\newunicodechar{₁}{\ensuremath{_1}}
\newunicodechar{₂}{\ensuremath{_2}}
\newunicodechar{₃}{\ensuremath{_3}}
\newunicodechar{₄}{\ensuremath{_4}}
\else
\usepackage{fontspec}
\usepackage{polyglossia}\setmainlanguage{english}\setotherlanguages{latin}
\fi
\usepackage{microtype}
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage{setspace}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs,array}
\usepackage{graphicx}
\usepackage{xcolor}
\usepackage[hidelinks]{hyperref}
\usepackage[most]{tcolorbox}

\newtcolorbox{statement}[1][]{enhanced, breakable, colback=white, colframe=black!55, boxrule=0.6pt, arc=0pt,
  left=6pt, right=6pt, top=3pt, bottom=3pt, before skip=8pt, after skip=8pt,
  title={#1}, coltitle=black, colbacktitle=black!6, fonttitle=\small\bfseries}
\theoremstyle{plain}
\newtheorem{proposition}{Proposition}
\theoremstyle{remark}

\newcommand{\leancommit}{0a84408}
\newcommand{\lean}[2]{\href{https://github.com/Commutator-IO/EulerArchivesProofs/blob/\leancommit/Euler/#1/#2.lean}{\texttt{Euler/#1/#2.lean}}}
\makeatletter\g@addto@macro\UrlBreaks{\do\_}\makeatother
\newcommand{\decl}[1]{\nolinkurl{#1}}
\newcommand{\q}[1]{«\,#1\,»}
\newcommand{\la}[1]{\textlatin{\emph{#1}}}
\newcommand{\piece}[1]{x^{-#1}\!\int x^{#1}dx\,\tfrac{1-x^n}{1-x}}

\title{A slip in Euler's partial fractions\\ (E25, \emph{Methodus generalis summandi progressiones}, 1738)}
\author{Michel Hua\\[2pt]\small Independent researcher, Paris, France\thanks{ORCID 0009-0002-8304-0683. This text, the transcription it reads and the Lean proofs it cites were written by Claude Opus~5.5 (Anthropic) under the author's direction.}}
\date{14 December 2026}

\begin{document}
\maketitle

\begin{abstract}
\noindent In §.~11 of E25, \la{Methodus generalis summandi progressiones} (\emph{Commentarii
academiae scientiarum Petropolitanae}~6, 1738), Euler sums the progression with general term
$x^n/\bigl((an + b)(cn + e)(fn + g)\bigr)$ and writes the result as a sum of three integrals, one
for each factor. He then states, as something that \q{appears at the same time}, the formula for
four factors. The three-factor formula is right. The four-factor formula, beyond two misprints,
keeps the first powers $a, c, f, h$ as coefficients where the squares $a^2, c^2, f^2, h^2$ are
needed. We give the general rule (the coefficient is $p^{m-2}$ for $m$ factors) with its short
proof, a numerical counterexample to the printed formula, and Lean proofs of the corrected
formula and of the counterexample. Nothing later in the memoir uses the faulty formula. The
\emph{Opera Omnia} reprint (1924) corrects the misprints and keeps the first powers, without a note.
\end{abstract}

\section{Context}\label{sec:context}

E25, \la{Methodus generalis summandi progressiones}~\cite{e25,archive}, was printed in the
\emph{Commentarii academiae scientiarum Petropolitanae}~6 (for 1732/33, published 1738),
pp.~68--97, and reprinted in the \emph{Opera Omnia}, Series~I, vol.~14, pp.~42--72~\cite{oo}. Its
aim is to find the \q{summatory term} $s$ of a progression from its general term, that is, the
sum of the first $n$ terms as a function of~$n$. For general terms of the form $x^n/A$, with $A$
a polynomial in $n$ that splits into linear factors, Euler's device is to multiply the partial
sum by a power of $x$ and differentiate, once for each factor, until the denominators disappear
and the series becomes geometric; integrating back gives $s$ as an iterated integral (§§.~9--11).

The basic case is one factor (§.~9). For $p, q$ constants and $x$ the variable,
\begin{equation}\label{eq:piece}
x^{-q/p}\!\int_0^x t^{q/p}\,\frac{1 - t^n}{1 - t}\,dt
= \sum_{j=1}^{n} \frac{x^j}{j + q/p}
= p\sum_{j=1}^{n} \frac{x^j}{pj + q},
\end{equation}
since $\frac{1 - t^n}{1 - t} = 1 + t + \dots + t^{n-1}$. Euler writes the left side as
$x^{-q/p}\int x^{q/p}dx\,(\frac{1 - x^n}{1 - x})$, the integral being taken so that it vanishes
at $x = 0$; we abbreviate it~$\piece{q/p}$. Each such piece is the summatory term of
$x^n/(n + q/p)$. So, once the iterated integral of a product of $m$ factors is resolved into
single pieces, the coefficient of each piece is the coefficient of $1/(n + q_i/p_i)$ in the
partial-fraction decomposition of $1/\prod_i (p_i n + q_i)$, and the page we study needs no
other algebra.

The memoir was transcribed for this note from the scan of the first printing in the Euler
Archive~\cite{archive}. Page numbers below are those of that printing. The \emph{Opera Omnia}
reprint is discussed in Section~\ref{sec:oo}.

\section{The page}\label{sec:page}

In §.~10 (pp.~76--79) Euler treats two factors and finds, at $x$ general,
\[
s = \frac{x^{\frac ba - \frac ec}\int x^{\frac ec}dx\,(\frac{1 - x^n}{1 - x})
- \int x^{\frac ba}dx\,(\frac{1 - x^n}{1 - x})}{(bc - ae)\,x^{\frac ba}}
= \frac{\piece{e/c} - \piece{b/a}}{bc - ae},
\]
which agrees with
$\frac{1}{(an+b)(cn+e)} = \frac{1}{bc - ae}\bigl(\frac{1}{n + e/c} - \frac{1}{n + b/a}\bigr)$.

\paragraph{Three factors (§.~11, pp.~79--80).} For the general term
$x^n/\bigl((an + b)(cn + e)(fn + g)\bigr)$ two more differentiations give
\[
s = \frac{1}{acf\,x^{\frac ba}}\int x^{\frac ba - \frac ec - 1}dx\int x^{\frac ec - \frac gf - 1}dx
\int x^{\frac gf}dx\,\Bigl(\frac{1 - x^n}{1 - x}\Bigr),
\]
and then, \q{so that not several integral signs stand one after another},
\begin{equation}\label{eq:three}
s = \frac{f\,\piece{g/f}}{(bf - ag)(ef - cg)} + \frac{c\,\piece{e/c}}{(bc - ae)(cg - ef)}
+ \frac{a\,\piece{b/a}}{(ae - bc)(ag - bf)} .
\end{equation}
This is right (Section~\ref{sec:rule}). One misprint precedes it: the exponent of the innermost
integral in the line before the iterated integral is printed $\frac fg$ for $\frac gf$; it is
correct in the following lines.

\paragraph{Four factors (p.~80).} Euler goes on (Figure~\ref{fig:p80}): \q{Ex hoc simul apparet,
si plures fuerint factores in termino generali, quam formam habitura sit summa} (from this it
appears at the same time what form the sum will have if there are more factors in the general
term). For $x^n/\bigl((an + b)(cn + e)(fn + g)(hn + k)\bigr)$ he writes the iterated integral
with the factor $1/(acfh\,x^{b/a})$, which is right, and then the expansion, read on the scan as
\begin{equation}\label{eq:four-printed}
\begin{aligned}
s ={}& \frac{a\,\piece{b/a}}{(ae - bc)(ag - bf)(ak - bh)}
+ \frac{c\,\piece{e/c}}{(bc - ae)(cg - ef)(ck - eh)}\\
&+ \frac{f\,\piece{g/f}}{(bf - ag)(ef - cg)(fk - \underline{gk})}
+ \frac{\underline{k\,x^{k/h}}\!\int x^{k/h}dx\,(\frac{1 - x^n}{1 - x})}{(bh - ak)(eh - ck)(gh - fk)} .
\end{aligned}
\end{equation}
The letter $h$ of the fourth factor is cut in this fount like a~$b$; it is read $h$ throughout,
as the iterated integral and the denominators require.

\begin{figure}[ht]
\centering
\includegraphics[width=0.78\textwidth]{fig-p80.png}
\caption{E25, p.~80 of the 1738 printing: the end of the three-factor formula~\eqref{eq:three}
and the four-factor formula~\eqref{eq:four-printed}. Facsimile from the scan of the Euler
Archive~\cite{archive}, cleaned.}\label{fig:p80}
\end{figure}

The two underlined places are misprints of the ordinary kind. In the third denominator
$fk - gk$ stands for $fk - gh$: every other difference on the page has the form
$p_iq_j - q_ip_j$, and $fk - gk = (f - g)k$ is not of it. In the last numerator $k\,x^{k/h}$
stands for $h\,x^{-k/h}$, the pattern of the three other terms. With these two corrections the
formula still differs from the right one in its four coefficients, which should be $a^2$, $c^2$,
$f^2$, $h^2$. This slip is Euler's own rather than the compositor's: no setting error turns $a^2$
into $a$ four times, and he presents the passage from three to four factors as evident.

\section{The rule and the slip}\label{sec:rule}

\begin{proposition}\label{prop:rule}
Let $m \ge 2$, and let $p_1, \dots, p_m, q_1, \dots, q_m$ be elements of a field~$K$, with every
$p_i \ne 0$ and $D_{ij} = p_iq_j - q_ip_j \ne 0$ for $i \ne j$. Then, for every $n \in K$
with $p_in + q_i \ne 0$ for all~$i$,
\begin{equation}\label{eq:rule}
\frac{1}{\prod_{i=1}^m (p_in + q_i)}
= \sum_{i=1}^m \frac{p_i^{m-2}}{\prod_{j \ne i} D_{ij}}\cdot\frac{1}{n + q_i/p_i}
= \sum_{i=1}^m \frac{p_i^{m-1}}{\prod_{j \ne i} D_{ij}}\cdot\frac{1}{p_in + q_i} .
\end{equation}
\end{proposition}

\begin{proof}
The roots $r_i = -q_i/p_i$ of the denominator are distinct, since $r_i = r_j$ means $D_{ij} = 0$.
So $1/\prod_j (p_jt + q_j) = \sum_i C_i/(t - r_i)$ with
\[
C_i = \frac{1}{p_i\prod_{j \ne i}(p_jr_i + q_j)}
= \frac{1}{p_i\prod_{j \ne i}(p_iq_j - p_jq_i)/p_i}
= \frac{p_i^{m-2}}{\prod_{j \ne i} D_{ij}},
\]
the usual formula for the coefficient at a simple pole (or, equivalently, Lagrange interpolation
of the constant~$1$ at the nodes~$r_i$). This is the first form of~\eqref{eq:rule}; the second
follows from $\frac{1}{n + q_i/p_i} = \frac{p_i}{p_in + q_i}$.
\end{proof}

For the factors $(a, b), (c, e), (f, g), (h, k)$ in Euler's order, $D_{ij}$ gives exactly his
denominators: $ae - bc$, $ag - bf$, $ak - bh$ for the first factor, $bc - ae$, $cg - ef$,
$ck - eh$ for the second, and so on. By~\eqref{eq:piece}, Euler's summatory term is
$s = \sum_{j=1}^n x^j/\prod_i(p_ij + q_i)$, and applying~\eqref{eq:rule} term by term,
\[
s = \sum_{i=1}^m \frac{p_i^{m-2}}{\prod_{j \ne i} D_{ij}}\;\piece{q_i/p_i}.
\]
For $m = 2$ the coefficients are $1$, as in §.~10; for $m = 3$ they are $a, c, f$, as
in~\eqref{eq:three}; for $m = 4$ they are $a^2, c^2, f^2, h^2$, and the four-factor formula of
p.~80 should read
\begin{equation}\label{eq:four-correct}
\begin{aligned}
s ={}& \frac{a^2\,\piece{b/a}}{(ae - bc)(ag - bf)(ak - bh)}
+ \frac{c^2\,\piece{e/c}}{(bc - ae)(cg - ef)(ck - eh)}\\
&+ \frac{f^2\,\piece{g/f}}{(bf - ag)(ef - cg)(fk - gh)}
+ \frac{h^2\,\piece{k/h}}{(bh - ak)(eh - ck)(gh - fk)} .
\end{aligned}
\end{equation}
Euler kept the exponent of $m = 3$. With the fractions $1/(n + q_i/p_i)$ in Euler's shape the exponent is $m - 2$; with
the polynomial denominators $1/(p_in + q_i)$ it is $m - 1$, so that the numerators in that form
are $a^3, c^3, f^3, h^3$ (the Lean statement \decl{four_factors_poly} below).

Euler could have caught the slip without computing: for $m \ge 2$ the left side of~\eqref{eq:rule}
is $O(n^{-m})$ as $n \to \infty$, so the coefficients of the $1/(n + q_i/p_i)$ must sum to zero.
With the printed first powers they do not in general.

\paragraph{A counterexample.} Take
\[
(n, a, b, c, e, f, g, h, k) = (3, 2, 1, 3, 5, 1, 4, 5, 2).
\]
The factors are $an + b = 7$, $cn + e = 14$, $fn + g = 7$, $hn + k = 17$, and the six
differences $ae - bc = 7$, $ag - bf = 7$, $ak - bh = -1$, $cg - ef = 7$, $ck - eh = -19$,
$fk - gh = -18$ are all nonzero. The left side is $1/(7 \cdot 14 \cdot 7 \cdot 17) = 1/11662$.
The right side of~\eqref{eq:four-printed}, with the two misprints corrected and the printed first
powers, is $-13627/1994202$; with the squares it is $1/11662$. (Two factors are equal here,
$an + b = fn + g = 7$ at $n = 3$, but the identity is between rational functions of~$n$ and only
the conditions of Proposition~\ref{prop:rule} matter.) The three-factor formula~\eqref{eq:three},
checked in the same way and symbolically, holds.

\paragraph{Later sections.} Nothing later in the memoir uses the expanded four-factor formula. In §.~12 (p.~81) Euler treats equal factors, $x^n/(an + b)^3$, by putting
$c = f = a$, $e = g = b$ in the iterated integral of §.~11, not in the expansion (whose
denominators would vanish), and obtains forms with powers of $\log x$; the general term
$x^n/(an + b)^m$ is handled the same way. §.~13 (p.~84) refers back to §.~11 only for the remark
that all such progressions are summed algebraically or by logarithms. The special case $x = 1$
written after the four-factor formula on p.~80 is unaffected too: it concerns three factors.

\section{The translation, the \emph{Opera Omnia}, and the Lean check}\label{sec:oo}

\paragraph{The English translation.} A.~Aycock's English translation for the Euler-Kreis
Mainz~\cite{aycock}, described in the Euler Archive record of E25~\cite{archive} as a draft
translation (PDF dated 29 February 2020 in its metadata), was read at §.~11 (its p.~15). It
follows Euler's coefficients $a, c, f, h$ in the four-factor formula, as a translation should,
and prints the three misprints in corrected form: $fk - gh$ in the third denominator,
$hx^{-k/h}$ in the last numerator, and the exponent $\frac gf$ where the first printing has
$\frac fg$. Its title note gives the \emph{Opera Omnia} reprint as its reference, and its
corrections are exactly those of that edition.

\paragraph{The \emph{Opera Omnia}.} In the reprint edited by C.~Boehm and G.~Faber,
\emph{Opera Omnia} I.14 (1924)~\cite{oo}, §.~11 of E25 is on pp.~53--54. It was read in the
publisher's preview on Google Books, where p.~55 is not shown. The editors correct the three
misprints without comment: $fk - gh$, $hx^{-k/h}$ and the exponent $\frac gf$. They print the
four-factor formula with the coefficients $a, c, f, h$, and p.~54 has neither a footnote nor a
note marker on the formula. The slip therefore passed into the standard edition unremarked; the
2020 translation, which takes that edition as its reference, keeps it as well. Nor is the slip
mentioned in the Euler Archive record. The one secondary source we know with a chapter on E25,
C.~E.~Sandifer's \emph{The Early Mathematics of Leonhard Euler}~\cite{spectrum}, pp.~67--73
(read in the publisher's preview on Google Books), says on p.~72 that Euler skips steps for the
progressions with three and four factors, whose calculations and answers grow ever more
unwieldy, and that denominators such as $(ae - bc)(ag - bf)(ak - bh)$ vanish when factors
repeat; it does not discuss the coefficients and does not mention the slip.
The older literature we could read is silent as well: Eneström's index~\cite{enestrom}
describes E25 as giving the summation formula and the summation of many series by integral
calculus, and J.~E.~Hofmann's account of the summation formula~\cite{hofmann1957} passes over
the special summations of E25 as being of little interest today. We have not seen Hofmann's longer
study of Euler's first work on series~\cite{hofmann1959}, which is the likeliest place for a
detailed reading of §.~11.

\paragraph{Euler's later work.} Euler does not come back to the four-factor formula. In E47~\cite{e47},
he recalls in §.~1 the method he had mentioned three years before, in E25, and restates its summation
formula in §.~2, but treats no product of several linear factors and corrects nothing in E25. In
the \emph{Introductio} of 1748~\cite{introductio}, Book~I, ch.~2, §§.~39--41, he gives the general
rule: if $p - qz$ is a simple factor of the denominator, $N = (p - qz)S$, the numerator of the
partial fraction $A/(p - qz)$ is $M/S$ taken at $z = p/q$. Applied to
$1/\prod_i (p_in + q_i)$, this rule gives the coefficients of Proposition~\ref{prop:rule}, with
the squares for four factors, but the \emph{Introductio} does not return to E25.

\paragraph{Lean.} The file \lean{Analysis}{E025} in
\href{https://github.com/Commutator-IO/EulerArchivesProofs}{EulerArchivesProofs}, built on
Mathlib~\cite{mathlib}, proves the algebraic identities behind the page over any field; the
integrals themselves are not formalised. Statements read on a page carry the annotation
\verb|@[euler "E25, 80"]|. The main declarations are:
\begin{itemize}
\item \decl{add_div_eq} and \decl{euler_shape}: the passage between $1/(n + q/p)$ and
$p/(pn + q)$;
\item \decl{three_factors_poly} and \decl{three_factors}: formula~\eqref{eq:three}, as printed,
in both shapes;
\item \decl{four_factors_poly} and \decl{four_factors}: the corrected four-factor formula, with
numerators $a^3, \dots$ in the polynomial shape and $a^2, \dots$ in Euler's;
\item \decl{fourPrinted} and \decl{four_factors_printed_false}: the printed right side (misprints
corrected, first powers kept) and the counterexample above.
\end{itemize}
The statement of the corrected formula, in full, is
\begingroup\footnotesize
\begin{verbatim}
theorem four_factors (n a b c e f g h k : K) (ha : a ≠ 0) (hc : c ≠ 0) (hf : f ≠ 0)
    (hh : h ≠ 0) (h₁ : a * n + b ≠ 0) (h₂ : c * n + e ≠ 0) (h₃ : f * n + g ≠ 0)
    (h₄ : h * n + k ≠ 0) (hac : a * e - b * c ≠ 0) (haf : a * g - b * f ≠ 0)
    (hah : a * k - b * h ≠ 0) (hcf : c * g - e * f ≠ 0) (hch : c * k - e * h ≠ 0)
    (hfh : f * k - g * h ≠ 0) :
    1 / ((a * n + b) * (c * n + e) * (f * n + g) * (h * n + k)) =
      a ^ 2 / ((a * e - b * c) * (a * g - b * f) * (a * k - b * h)) * (1 / (n + b / a)) +
      c ^ 2 / ((b * c - a * e) * (c * g - e * f) * (c * k - e * h)) * (1 / (n + e / c)) +
      f ^ 2 / ((b * f - a * g) * (e * f - c * g) * (f * k - g * h)) * (1 / (n + g / f)) +
      h ^ 2 / ((b * h - a * k) * (e * h - c * k) * (g * h - f * k)) * (1 / (n + k / h))
\end{verbatim}
\endgroup
\noindent where \texttt{K} is any field. Its coefficients can be compared term by term with
those of~\eqref{eq:four-correct}; the passage from this identity to the integral form is
\eqref{eq:piece}, which is not formalised. The identities are proved by clearing denominators and
\texttt{ring}; the counterexample \decl{four_factors_printed_false} is proved by evaluating at
$(3, 2, 1, 3, 5, 1, 4, 5, 2)$ with \texttt{norm\_num}. The general rule~\eqref{eq:rule} for
arbitrary~$m$ is not formalised. The links point to commit \texttt{\leancommit}, whose
continuous-integration build passed and which contains no \texttt{sorry} and no axiom.

\paragraph{Computer algebra.} The difference between the two sides of~\eqref{eq:three}, and of
the four-factor formula with squares, was also simplified to zero symbolically, and the
counterexample recomputed in exact rational arithmetic.

\section{Conclusion}

On p.~80 of E25 Euler extends his three-factor summation formula to four factors \q{at the same
time}, and keeps the first powers of the leading coefficients where the squares are needed. In
his shape the general coefficient is $p_i^{m-2}/\prod_{j \ne i}(p_iq_j - q_ip_j)$, which follows
in one line from residues. Two ordinary misprints sit on the same line. The memoir does not use
the formula later. The \emph{Opera Omnia} of 1924 corrects the misprints and keeps the
coefficients, and the 2020 draft English translation follows it. Sandifer's chapter on
E25~\cite{spectrum} passes over these progressions without remarking on the coefficients. The author checked against the scan the formulas of pp.~79--80 that the
note relies on: the three- and four-factor formulas, their first-power coefficients, the three
misprints and Figure~\ref{fig:p80}.

\paragraph{Acknowledgements.} We thank Alexander Aycock, whose English translation for the
Euler-Kreis Mainz made the reading of this memoir much easier.

\end{document}